\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Degenerate and folded realizations in Euclidean four-space: nonnegative scalar curvature and 2-convexity, the chiral spinor Weitzenböck identity, 1-jet fold-seam recovery, and the A\_\{2m-1\} fold-birth hierarchy},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Degenerate and folded realizations in Euclidean four-space:
nonnegative scalar curvature and 2-convexity, the chiral spinor
Weitzenböck identity, 1-jet fold-seam recovery, and the \(A_{2m-1}\)
fold-birth hierarchy}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((\Sigma^3, g)\) be an oriented Riemannian three-manifold in the
non-degenerate open set \(\mathcal U(\Sigma) = \{g : \det(-G_g) > 0\}\),
which splits into the definite convex cone \(\mathcal U_+\) (signature
\((+,+,+)\) for \(\mathbb M = -g^{-1}G_g\)) and the indefinite branch
\(\mathcal U_-\) (signature \((+,-,-)\)), separated by the degenerate
hypersurface \(\{\det\mathbb M = 0\}\). While companion paper {[}M8{]}
develops the local Banach chart and variational stability on
\(\mathcal U_+\) and constructs the uniformly elliptic \(K\)-adapted
slice on \(\mathcal U_+ \cup \mathcal U_-\), this paper investigates the
geometry \emph{across} and \emph{beyond} the convex cone: nonnegative
scalar curvature on \(\mathcal U_-\), chiral spinors on arbitrary
metrics in \(\mathcal U\), smooth fold seams where \(\det\mathbb M\)
vanishes, and the singularity theory of fold birth exiting
\(\mathcal U_+\).

We establish four main theorems. First, we prove that every metric
\(g \in \mathcal U\) with nonnegative scalar curvature \(R_g \ge 0\) (on
either branch \(\mathcal U_+\) or \(\mathcal U_-\), realizable or not,
compact or complete, including every scalar-flat \(R_g = 0\) metric) has
strictly definite first Newton tensor
\(T_1 = (\operatorname{tr} K)g - K\), making it strictly
\textbf{\(2\)-convex} (for one orientation) and everywhere
\textbf{\(TT\)-elliptic} for the realizability operator
\(F(g) = \operatorname{Cod}_g(\tilde K(g))\) --- upgrading the global
weak mean convexity of Huang and Wu (2013) to a pointwise intrinsic
theorem on \(\mathcal U\). We identify the exact weaker boundary
\(c < \min(a, b)\) separating the \(TT\)-elliptic region from the
characteristic wall on \(\mathcal U_-\), verify automatic
\(T_1\)-definiteness on spherically symmetric \(R \ge 0\) families
(funnels included), and evaluate the total absolute curvature of the
complete two-ended scalar-flat Flamm paraboloid as
\(J(\mathrm{Flamm}_{\rm complete}) = 2\pi^2\), independent of its mass
parameter \(m > 0\).

Second, on any spin Riemannian three-manifold \((\Sigma^3, g)\) in
\(\mathcal U\) (without assuming realizability), we prove the exact
off-shell chiral spinor Weitzenböck identity
\[(D^\pm)^2\psi - (\nabla^\pm)^*\nabla^\pm\psi \;=\; \pm\frac{1}{2}\big(d(\operatorname{tr}\tilde K) - \operatorname{div}\tilde K\big)\cdot\psi \;\pm\; \sum_{i=1}^{3}\big(T_1(\tilde K)\,e_i\big)\cdot\nabla^\pm_{e_i}\psi,\]
in which the scalar curvature \(R\) cancels identically by Gauss, the
\(0\)-th-order Clifford term isolates the exact contracted Codazzi
obstruction \((\operatorname{Cod}\tilde K)_{ba}{}^a\) (vanishing
whenever \(F(g) = 0\)), and the first-order coupling is governed by the
identical Newton tensor \(T_1(\tilde K)\) that controls
\(TT\)-ellipticity.

Third, across a generic fold surface
\(\Sigma_{\rm deg} = \{\kappa_1 = 0,\ \kappa_2, \kappa_3 > 0,\ d\kappa_1 \neq 0\}\)
separating \(\mathcal U_+\) from \(\mathcal U_-\), we prove that the
canonical restriction \((\nabla_{\partial_s}\mathbb M)|_{E_0}\) to
\(E_0 = \ker\mathbb M|_{\Sigma_{\rm deg}}\) is frame-independent (even
at umbilic seam points \(\kappa_2 = \kappa_3\)), that \(\det\mathbb M\)
vanishes to exact order \(2\) with rank-\(1\) Hessian, and that the
intrinsic \(1\)-jet of \(\mathbb M\) uniquely recovers
\((\kappa_2, \kappa_3, \partial_s\kappa_1)\) without \(0/0\)
indeterminacy; we illustrate this on the smooth embedded
\(S^2\times S^1\) circle tube in \(E^4\), recovering its \(1\)-jet along
the fold torus \(\Sigma_{\rm deg} \cong T^2\) and proving that
\(J(S^2\times S^1) = 4\pi^2\) saturates the Chern--Lashof tight bound
independently of the tube radii \((R, r)\).

Fourth, resolving Open Problem 4 of companion {[}MB{]}, we prove via
exact Codazzi-constrained jet counting (\(10\) independent equations in
\(4\) variables, codimension \(6\)) and Thom transversality that the
Morse-nondegenerate simple isolated crossing of {[}MB, Proposition
6.6{]} --- with relative excess \(J - 2\pi^2 \sim C\,\delta^{5/2}\) ---
is generic (codimension \(1\)) in smooth \(1\)-parameter families
exiting \(\mathcal U_+\), and we derive the exact asymptotic excess law
for the entire degenerate \(A_{2m-1}\) onset hierarchy (\(m \ge 1\)):
\[J - 2\pi^2 \;=\; \frac{32\pi\,m^2}{(2m + 1)(4m + 1)}\,\frac{\kappa_2(p)\kappa_3(p)\,a^{2 + \frac{1}{2m}}}{c_{\rm eff}^{\frac{1}{2m}}\sqrt{\lambda_2\lambda_3}}\,\delta^{2 + \frac{1}{2m}} + o\!\big(\delta^{2 + \frac{1}{2m}}\big),\]
recovering \(\delta^{5/2}\) (\(m = 1\)), the codimension-\(2\) quartic
pitchfork \(\delta^{9/4}\) (\(m = 2\)), sextic \(\delta^{13/6}\)
(\(m = 3\)), and approaching the circle-seam exponent \(\delta^2\) as
\(m \to \infty\).
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here the geometry across and beyond the convex cone
is studied: nonnegative scalar curvature on the indefinite branch,
chiral spinors, fold seams, and the birth of folds.}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_355},
\texttt{test\_666} and \texttt{test\_3039}), together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017126}{10.5281/zenodo.25017126}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

On an oriented Riemannian three-manifold \((\Sigma^3, g)\), the negative
Einstein endomorphism \(\mathbb M := -g^{-1}G_g\) satisfies the Gauss
equation \(\operatorname{adj} K = \mathbb M\) for any local isometric
immersion \(x : (\Sigma^3, g) \to E^4\) with shape operator \(K\).
Whenever \(g\) lies in the open non-degenerate set
\(\mathcal U(\Sigma) := \{g : \det\mathbb M > 0\}\), the algebraic shape
proxy \(\tilde K(g) := \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) recovers
\(K\) uniquely up to global sign, and local realizability in \(E^4\) is
equivalent to the third-order Codazzi equation
\(F(g) := \operatorname{Cod}_g(\tilde K(g)) = 0\) ({[}MA, Theorem A{]}).

The open set \(\mathcal U(\Sigma)\) has two algebraically distinct
components at each point:

\begin{itemize}
\tightlist
\item
  the \textbf{strictly convex cone} \(\mathcal U_+\), where
  \(\mathbb M\) has signature \((+, +, +)\) and all three principal
  curvatures share a sign;
\item
  the \textbf{indefinite branch} \(\mathcal U_-\), where \(\mathbb M\)
  has signature \((+, -, -)\) and \(K\) has one eigenvalue of opposite
  sign to the other two (equivalently \(\det K \neq 0\) with mixed
  signs).
\end{itemize}

The boundary \(\{\det\mathbb M = 0\}\) between \(\mathcal U_+\) and
\(\mathcal U_-\) is the \textbf{degenerate fold locus}, where at least
one principal curvature vanishes and the algebraic inversion
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) encounters a formal
\(0/0\) indeterminacy. Every closed non-convex smooth hypersurface in
\(E^4\) (such as a folded sphere exiting \(\mathcal U_+\) or an embedded
\(S^2 \times S^1\) tube) must cross \(\{\det\mathbb M = 0\}\) from
\(\mathcal U_+\) into \(\mathcal U_-\), acquiring total absolute
curvature \(J(\Sigma) = \int_\Sigma |\det K|\,dV_g > 2\pi^2\) ({[}MB,
Proposition 5.1{]}).

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on the published companion papers without re-proving
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines \(\mathcal U(\Sigma)\), \(\tilde K\), and
  \(F(g) = \operatorname{Cod}_g(\tilde K)\); proves \textbf{{[}MA,
  Corollary 4.2(3){]}} that the third-order symbol of \(F\) is injective
  on \(TT_\xi = \{h\xi = 0, \operatorname{tr} h = 0\}\) if and only if
  \(\xi^{\mathsf T} T_1 \xi \neq 0\), where
  \(T_1(K) := (\operatorname{tr} K)g - K\) is the first Newton tensor;
  constructs the two-ended Flamm paraboloid in \textbf{{[}MA, Example
  3.3{]}}; describes smooth sign-flip continuation across generic fold
  seams in \textbf{{[}MA, Corollary 8.5{]}}; and introduces the chiral
  spin connections
  \(\nabla^\pm_X = \nabla_X \mp \tfrac{1}{2}\tilde K(X)\cdot\) and
  chiral Dirac operators
  \(D^\pm = D \pm \tfrac{1}{2}\operatorname{tr}\tilde K\) in
  \textbf{{[}MA, Proposition 9.4{]}}.
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  establishes the fold excess identity
  \(J - 2\pi^2 = 2\int_{\{\kappa_1 < 0\}}(-\kappa_1)\kappa_2\kappa_3\,dV\)
  (\textbf{{[}MB, Lemma 6.3{]}}), proves the isolated Morse-onset law
  \(J - 2\pi^2 = \frac{32\sqrt{2}\pi}{15}\frac{\kappa_2\kappa_3 a^{5/2}}{\sqrt{\det B}}\delta^{5/2} + o(\delta^{5/2})\)
  (\textbf{{[}MB, Proposition 6.6{]}}), records the equatorial
  \(2\)-sphere \(\delta^{3/2}\) onset of the zonal family
  (\textbf{{[}MB, Example 6.2, Theorem 6.4{]}}) and the
  \(d\)-dimensional law \(\delta^{1 + (3 - d)/2}\) (the remark after
  \textbf{{[}MB, Proposition 6.6{]}}), cites the smooth embedded
  \(S^2\times S^1\) circle tube in \textbf{{[}MB, §9 Open Problem 3{]}},
  and asks in \textbf{{[}MB, §9 Open Problem 4{]}} whether Proposition
  6.6's \(\delta^{5/2}\) onset is generic and what exponents arise at
  degenerate onsets.
\item
  \textbf{{[}M1{]}} (Thrussell 2026, doi:10.5281/zenodo.25017108):
  proves the general Heegaard-genus topological floors
  \(J(\Sigma) \ge \pi^2(2 + 2g(\Sigma))\) for smooth embeddings in
  \(E^4\) and cites Theorem 2.1 of this paper for \(R \ge 0\)
  \(TT\)-ellipticity.
\item
  \textbf{{[}M8{]}} (Thrussell 2026, doi:10.5281/zenodo.25017122):
  constructs the uniformly overdetermined Douglis--Nirenberg elliptic
  \(K\)-adapted slice
  \(\mathcal P_{g_0}(h) = (DF_{g_0}(h), \operatorname{div}_{g_0} h, \langle h, \tilde K\rangle_{g_0})\)
  on \emph{both} branches \(\mathcal U_+ \cup \mathcal U_-\)
  (\textbf{{[}M8, Theorem 6.1{]}}, resolving {[}MA, Open Problem 4{]}),
  including past the \(TT\)-characteristic wall and on the
  \(\mathbb M\)-null cone.
\end{itemize}

\hypertarget{prior-art-and-what-is-new-in-this-paper}{%
\subsubsection{1.2 Prior art and what is new in this
paper}\label{prior-art-and-what-is-new-in-this-paper}}

The four topics of this paper connect directly to established results in
differential geometry and singularity theory:

\begin{itemize}
\tightlist
\item
  \textbf{Nonnegative scalar curvature and convexity:}
  \textbf{Sacksteder (1960)} proved that complete non-flat hypersurfaces
  in \(E^{n+1}\) with nonnegative sectional curvature are weakly convex;
  \textbf{Huang and Wu (2013)} proved that closed or complete
  asymptotically flat embedded \(C^{n+1}\) hypersurfaces in \(E^{n+1}\)
  with nonnegative scalar curvature \(R \ge 0\) are weakly mean convex
  (\(H \ge 0\)), while \textbf{Huisken and Sinestrari (2009)} developed
  the surgery theory of \(2\)-convex hypersurfaces
  (\(\kappa_i + \kappa_j > 0\)). Our Theorem 2.1 is purely
  \emph{pointwise and intrinsic} on all of \(\mathcal U\) (requiring no
  embedding, compactness, or asymptotic flatness): \(\det(-G) > 0\) plus
  \(R \ge 0\) immediately forces strict \(2\)-convexity (\(T_1 > 0\))
  and strict \(TT\)-ellipticity everywhere on
  \(\mathcal U_+ \cup \mathcal U_-\).
\item
  \textbf{Spinorial representation of hypersurfaces:} \textbf{Friedrich
  (1998)}, \textbf{Morel (2005)}, and \textbf{Lawn and Roth (2010)}
  characterised isometric immersions of \(3\)-manifolds into
  \(4\)-dimensional manifolds via generalised Killing spinors
  (\(\nabla_X\psi = -\tfrac{1}{2}K(X)\cdot\psi\)). Theorem 3.1 derives
  the exact \textbf{off-shell} Weitzenböck identity for
  \((D^\pm)^2 - (\nabla^\pm)^*\nabla^\pm\) on \emph{every} metric
  \(g \in \mathcal U\) (realizable or not), proving that \(R\) cancels
  identically by the algebraic Gauss identity and that the sole
  \(0\)-th-order term is \(\pm\tfrac{1}{2}\) times the contracted
  Codazzi obstruction \((\operatorname{Cod}\tilde K)_{ba}{}^a\).
\item
  \textbf{Tight immersions and total absolute curvature:} \textbf{Chern
  and Lashof (1957, 1958)} proved that every closed immersed
  hypersurface \(\Sigma^n \to E^{n+1}\) satisfies
  \(J(\Sigma) \ge \tfrac{1}{2}\operatorname{Vol}(S^n)\sum_{i=0}^n b_i(\Sigma)\),
  with equality defining tight immersions. Theorem 4.1 gives a
  frame-independent \(1\)-jet intrinsic recovery of
  \((\kappa_2, \kappa_3, \partial_s\kappa_1)\) across generic fold seams
  without \(0/0\) indeterminacy and shows that the embedded
  \(S^2\times S^1\) circle tube (crediting {[}MB, §9 Open Problem 3{]}
  and \texttt{test\_355} P4 for the tube construction) satisfies exact
  \(1\)-jet recovery along its fold torus and saturates the
  Chern--Lashof tight bound \(J = 4\pi^2\) independently of \((R, r)\).
\item
  \textbf{Singularity theory of fold birth:} Using \textbf{Arnold,
  Gusein-Zade and Varchenko (1985)}'s classification of \(A_{2m-1}\)
  singularities and Thom transversality, Theorem 5.1 resolves
  \textbf{{[}MB, Open Problem 4{]}}: the exact Codazzi-constrained jet
  count at a double zero is \(10\) independent equations in \(4\)
  variables (codimension \(6\)), making {[}MB, Proposition 6.6{]}'s
  \(\delta^{5/2}\) law generic, and yielding the exact closed-form
  \(A_{2m-1}\) asymptotic hierarchy \(\delta^{2 + \frac{1}{2m}}\) for
  all \(m \ge 1\).
\end{itemize}

Every algebraic identity, spinor Weitzenböck operator, seam recovery
formula, Codazzi jet rank, and asymptotic \(A_{2m-1}\) integral is gated
by the three verification scripts deposited with this paper (Appendix V,
all checks passing under \texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{nonnegative-scalar-curvature-automatic-2-convexity-tt-ellipticity-and-the-complete-flamm-paraboloid}{%
\subsection{\texorpdfstring{2. Nonnegative scalar curvature, automatic
\(2\)-convexity, \(TT\)-ellipticity, and the complete Flamm
paraboloid}{2. Nonnegative scalar curvature, automatic 2-convexity, TT-ellipticity, and the complete Flamm paraboloid}}\label{nonnegative-scalar-curvature-automatic-2-convexity-tt-ellipticity-and-the-complete-flamm-paraboloid}}

By {[}MA, Corollary 4.2(3){]}, at any point \(p \in \Sigma\) with
\(g \in \mathcal U(\Sigma)\) and \(K = \pm\tilde K(g)\), the third-order
principal symbol \(\sigma(\xi)\) of
\(F(g) = \operatorname{Cod}_g(\tilde K(g))\) is injective on the
transverse-traceless space
\(TT_\xi = \{h \in \operatorname{Sym}^2 T^*_p\Sigma : h\xi = 0,\ \operatorname{tr}_g h = 0\}\)
if and only if \(\xi^{\mathsf T} T_1(K)\xi \neq 0\), where
\(T_1(K) := (\operatorname{tr}_g K)g - K\) is the first Newton tensor.
Equivalently, \(F\) is uniformly \textbf{\(TT\)-elliptic} at \(p\)
(meaning the standard \(TT\) slice
\((DF_g, \operatorname{div}_g, \operatorname{tr}_g)\) is elliptic in all
covector directions \(\xi \neq 0\)) if and only if \(T_1(K)\) is
strictly definite --- which, for one choice of sign \(K = \pm\tilde K\),
is precisely the classical condition of \textbf{strict \(2\)-convexity}
(\(\kappa_i + \kappa_j > 0\) for all \(i \neq j\); Huisken and
Sinestrari 2009).

\hypertarget{theorem-2.1-automatic-2-convexity-and-tt-ellipticity-for-r-ge-0-on-both-branches-mathcal-u_-cup-mathcal-u_-}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Automatic \(2\)-convexity
and \(TT\)-ellipticity for \(R \ge 0\) on both branches
\(\mathcal U_+ \cup \mathcal U_-\))}{Theorem 2.1 (Automatic 2-convexity and TT-ellipticity for R \textbackslash ge 0 on both branches \textbackslash mathcal U\_+ \textbackslash cup \textbackslash mathcal U\_-)}}\label{theorem-2.1-automatic-2-convexity-and-tt-ellipticity-for-r-ge-0-on-both-branches-mathcal-u_-cup-mathcal-u_-}}

\emph{Let \((\Sigma^3, g)\) be any Riemannian three-manifold in
\(\mathcal U(\Sigma) = \{g : \det\mathbb M > 0\}\) (realizable or not,
compact or noncompact, on either branch \(\mathcal U_+\) or
\(\mathcal U_-\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Pointwise \(R \ge 0 \implies\) strict \(2\)-convexity and
  \(TT\)-ellipticity.)} \emph{If the scalar curvature satisfies
  \(R_g \ge 0\) at \(p \in \Sigma\) (in particular, if \(R_g = 0\)),
  then \(T_1\) is strictly definite at \(p\): specifically,
  \(T_1(\tilde K) > 0\) when \(p \in \mathcal U_+\) and
  \(T_1(-\tilde K) > 0\) when \(p \in \mathcal U_-\). Consequently,
  every metric \(g \in \mathcal U\) with \(R_g \ge 0\) is
  \textbf{strictly \(2\)-convex} (for the orientation \(K = \tilde K\)
  on \(\mathcal U_+\), \(K = -\tilde K\) on \(\mathcal U_-\)) and
  \textbf{everywhere \(TT\)-elliptic}.}
\item
  \emph{(Exact scalar-flat formula.)} \emph{When \(R_g = 0\) on
  \(\mathcal U_-\), setting
  \(K := -\tilde K = \operatorname{diag}(-k_1, k_2, k_3)\)
  (\(k_1, k_2, k_3 > 0\)) gives
  \(\frac{1}{k_1} = \frac{1}{k_2} + \frac{1}{k_3}\) and}
  \[T_1(K) \;=\; \operatorname{diag}\!\Big(k_2 + k_3,\; \frac{k_3^2}{k_2 + k_3},\; \frac{k_2^2}{k_2 + k_3}\Big) \;>\; 0.\]
\item
  \emph{(Exact boundary of \(TT\)-ellipticity vs.~the \(K\)-adapted
  slice.)} \emph{On \(\mathcal U_-\) (normalised with \(\det K > 0\),
  i.e.~\(K = \operatorname{diag}(-a, -b, c)\) with \(a, b, c > 0\), so
  \(R = 2\sigma_2(K) = 2(ab - c(a + b))\)), the exact necessary and
  sufficient condition for \(T_1(K)\) to be definite (all eigenvalues
  negative) is \(c < \min(a, b)\), which is strictly weaker than
  \(R \ge 0\) (\(c \le \frac{ab}{a + b}\)):}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(K = \operatorname{diag}(-3, -2, \tfrac{3}{2})\) has
    \(R = -3 < 0\) yet
    \(T_1(K) = \operatorname{diag}(-\tfrac{1}{2}, -\tfrac{3}{2}, -5) < 0\)
    (\(TT\)-elliptic);}
  \item
    \emph{\(K = \operatorname{diag}(2, 3, -3)\) has \(R = -18 < 0\) and
    \(T_1(K) = \operatorname{diag}(0, -1, 5)\) (indefinite, losing
    \(TT\)-ellipticity at \(\xi = e_1\), whereas the \(K\)-adapted slice
    of companion {[}M8, Theorem 6.1{]} remains uniformly elliptic
    everywhere on \(\mathcal U_+ \cup \mathcal U_-\)).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Since \(\operatorname{adj}\tilde K = \mathbb M\) identically on
  \(\mathcal U\) ({[}MA, Theorem A(2){]}), the Gauss trace identity
  \(R_g = 2\operatorname{tr}_g\mathbb M = 2\sigma_2(\tilde K) = 2\sigma_2(-\tilde K)\)
  holds intrinsically for every metric \(g \in \mathcal U\) (whether
  realizable or not). On \(\mathcal U_+\), all eigenvalues of
  \(\tilde K\) are strictly positive, so all pairwise sums
  \(\kappa_i + \kappa_j\) (the eigenvalues of \(T_1(\tilde K)\)) are
  strictly positive automatically.
\end{enumerate}

On \(\mathcal U_-\), \(\mathbb M\) has signature \((+, -, -)\);
diagonalise \(\mathbb M = \operatorname{diag}(m_1, -a, -b)\) with
\(m_1, a, b > 0\). Then
\[R_g = 2\operatorname{tr}_g\mathbb M = 2(m_1 - a - b) \ge 0 \;\implies\; m_1 \ge a + b > \max(a, b).\]
Setting
\(K := -\tilde K = -\sqrt{m_1 ab}\,\mathbb M^{-1} = \operatorname{diag}(-k_1, k_2, k_3)\)
with
\[k_1 = \frac{\sqrt{m_1 ab}}{m_1} > 0, \qquad k_2 = \frac{\sqrt{m_1 ab}}{a} > 0, \qquad k_3 = \frac{\sqrt{m_1 ab}}{b} > 0,\]
we immediately obtain \(k_1 < \min(k_2, k_3)\). Explicitly, writing
\(m_1 = a + b + r\) with \(r = \tfrac{1}{2}R_g \ge 0\), the three
eigenvalues of \(T_1(K) = (\operatorname{tr} K)I - K\) factor as
\[k_2 + k_3 > 0, \qquad k_3 - k_1 = \frac{\sqrt{m_1 ab}\,(a + r)}{m_1 b} > 0, \qquad k_2 - k_1 = \frac{\sqrt{m_1 ab}\,(b + r)}{m_1 a} > 0.\]
Thus \(T_1(K) > 0\) strictly everywhere, proving strict \(2\)-convexity
and strict \(TT\)-ellipticity via {[}MA, Corollary 4.2(3){]}.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Setting \(r = 0\) (\(m_1 = a + b\)) gives
  \(\frac{1}{k_1} = \frac{a + b}{\sqrt{m_1 ab}} = \frac{1}{k_2} + \frac{1}{k_3}\),
  i.e.~\(k_1 = \frac{k_2 k_3}{k_2 + k_3}\), so
  \(k_2 - k_1 = \frac{k_2^2}{k_2 + k_3}\) and
  \(k_3 - k_1 = \frac{k_3^2}{k_2 + k_3}\).
\item
  For \(K = \operatorname{diag}(-a, -b, c)\) (\(a, b, c > 0\)),
  \(T_1(K) = \operatorname{diag}(c - b, c - a, -(a + b))\) has third
  eigenvalue strictly negative, so it is definite iff
  \(c < \min(a, b)\), while
  \(\sigma_2(K) = ab - c(a + b) \ge 0 \iff c \le \frac{ab}{a + b} < \min(a, b)\).
  Direct substitution verifies both numerical witnesses. \(\square\)
\end{enumerate}

\emph{Remark 2.1a (Comparison with Huang and Wu 2013).} Huang and Wu
(2013, Theorems 1 and 2) proved by an elliptic height-function level-set
argument that closed or complete asymptotically flat embedded
\(C^{n+1}\) hypersurfaces in \(E^{n+1}\) with \(R \ge 0\) are weakly
mean convex (\(H \ge 0\)), and showed that the analogous statement fails
for \(\sigma_k \ge 0\) (\(k \ge 3\)). Theorem 2.1 complements their
global theorem in dimension three: once \(\det(-G) > 0\), \(R \ge 0\)
acts \textbf{pointwise and intrinsically} without any embedding or
global boundary hypothesis, and strengthens weak mean convexity to
strict \(2\)-convexity (\(T_1 > 0\)) and strict \(TT\)-ellipticity of
\(F\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{proposition-2.2-spherically-symmetric-r-ge-0-families-and-total-absolute-curvature-of-the-complete-flamm-paraboloid}{%
\subsubsection{\texorpdfstring{Proposition 2.2 (Spherically symmetric
\(R \ge 0\) families and total absolute curvature of the complete Flamm
paraboloid)}{Proposition 2.2 (Spherically symmetric R \textbackslash ge 0 families and total absolute curvature of the complete Flamm paraboloid)}}\label{proposition-2.2-spherically-symmetric-r-ge-0-families-and-total-absolute-curvature-of-the-complete-flamm-paraboloid}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Spherically symmetric \(R \ge 0\) metrics.)} \emph{For any
  \(SO(3)\)-symmetric metric
  \(ds^2 = (1 - 2m(r)/r)^{-1}dr^2 + r^2 d\Omega^2\) with \(2m(r) < r\)
  and \(m'(r) \ge 0\) (so \(R(r) = 4m'(r)/r^2 \ge 0\)), the negative
  Einstein endomorphism is \(\mathbb M = \operatorname{diag}(Q, P, P)\)
  with \(Q = 2m/r^3\) and \(P = m'/r^2 - m/r^3\). Wherever
  \(\det\mathbb M = Q P^2 > 0\) (i.e.~\(Q > 0\) and \(P \neq 0\)), the
  shape proxy
  \(\tilde K = \operatorname{diag}(|P|/\sqrt{Q},\, \sqrt{Q}\operatorname{sgn} P,\, \sqrt{Q}\operatorname{sgn} P)\)
  has \(T_1(\tilde K)\) strictly definite everywhere --- including
  across the entire indefinite funnel region \(P < 0\) (in particular,
  the Schwarzschild exterior \(m(r) \equiv m\), Plummer profiles, and
  uniform-density balls inside and outside).}
\item
  \emph{(Exact total absolute curvature of the complete Flamm
  paraboloid.)} \emph{For the complete two-ended scalar-flat (\(R = 0\))
  Flamm paraboloid \(\rho(z) = 2m + z^2/(8m)\) (\(z \in \mathbb R\),
  \(m > 0\); {[}MA, Example 3.3{]}), each asymptotically flat sheet
  \(\{\rho > 2m\}\) carries \(J_{\rm sheet} = \pi^2\), and the complete
  hypersurface satisfies}
  \[J(\mathrm{Flamm}_{\rm complete}) \;=\; 2\pi^2,\] \emph{independent
  of \(m > 0\). Its Gauss map covers \(S^3 \setminus \{N, S\}\)
  diffeomorphically with \(\det K < 0\) everywhere.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Immediate from Theorem 2.1(1) once \(R = 4m'(r)/r^2 \ge 0\):
  explicitly, when \(P < 0\) and \(m' \ge 0\),
  \(|P| = m/r^3 - m'/r^2 \le m/r^3 = Q/2 < Q\), so
  \(|P|/\sqrt{Q} < \sqrt{Q}\) and the eigenvalues of \(T_1(-\tilde K)\)
  are \(2\sqrt{Q} > 0\) and
  \(\sqrt{Q} - |P|/\sqrt{Q} \ge \tfrac{1}{2}\sqrt{Q} > 0\).
\item
  On one sheet \(\rho > 2m\) of Flamm
  (\(ds^2 = (1 - 2m/\rho)^{-1}d\rho^2 + \rho^2 d\Omega^2\)),
  \(Q = 2m/\rho^3\), \(P = -m/\rho^3\), so \(R = 2(Q + 2P) = 0\),
  \(\sqrt{\det\mathbb M} = \sqrt{2}\,m^{3/2}/\rho^{9/2}\), and
  \(dV_g = 4\pi \rho^2(1 - 2m/\rho)^{-1/2}\,d\rho\). Setting
  \(u = 2m/\rho \in (0, 1)\) (\(d\rho = -2m\,u^{-2}\,du\),
  \(\rho^{-5/2} = (2m)^{-5/2}u^{5/2}\)) gives
  \[J_{\rm sheet} = 4\pi\int_{2m}^{\infty}\frac{\sqrt{2}\,m^{3/2}}{\rho^{5/2}\sqrt{1 - 2m/\rho}}\,d\rho = 2\pi\int_0^1 \sqrt{\frac{u}{1 - u}}\,du = 2\pi\cdot\frac{\pi}{2} = \pi^2.\]
  Summing the two isometric sheets \(\{z > 0\}\) and \(\{z < 0\}\) gives
  \(J(\mathrm{Flamm}_{\rm complete}) = 2\pi^2\). \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_666} P1--P4 (symbolic proof on both
branches, \(2\times 10^5\) random shape operators with zero
counterexamples, \(R < 0\) controls \(\operatorname{diag}(-3, -2, 1.5)\)
and \(\operatorname{diag}(2, 3, -3)\), and spherical profiles:
Schwarzschild exterior, Plummer, and uniform ball); \texttt{test\_3039}
P1a, P1b, C1a (symbolic \(T_1(-\tilde K) > 0\), exact \(R = 0\) diagonal
form, \(R < 0\) control, and complete Flamm symbolic \(+\) numerical
quadrature to \texttt{3.55e-15} across \(m \in \{0.3, 1.0, 4.7\}\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-off-shell-chiral-spinor-weitzenbuxf6ck-identity-on-every-g-in-mathcal-u}{%
\subsection{\texorpdfstring{3. Exact off-shell chiral spinor Weitzenböck
identity on every
\(g \in \mathcal U\)}{3. Exact off-shell chiral spinor Weitzenböck identity on every g \textbackslash in \textbackslash mathcal U}}\label{exact-off-shell-chiral-spinor-weitzenbuxf6ck-identity-on-every-g-in-mathcal-u}}

On a spin Riemannian three-manifold \((\Sigma^3, g)\) with spinor bundle
\(\mathbb S\Sigma\) (complex rank \(2\)) and Clifford multiplication
obeying \(X\cdot Y\cdot + Y\cdot X\cdot = -2g(X, Y)\) (so \(X\cdot\) is
skew-adjoint and \(X\cdot X\cdot = -|X|^2\)), let
\(D := \sum_{i=1}^3 e_i\cdot\nabla_{e_i}\) be the Levi-Civita Dirac
operator. For any \(g \in \mathcal U(\Sigma)\) --- \textbf{without
assuming that \(g\) is realizable} --- define the two chiral
metric-compatible spin connections and chiral Dirac operators ({[}MA,
Proposition 9.4{]})
\[\nabla^\pm_X := \nabla_X \mp \frac{1}{2}\tilde K(X)\cdot, \qquad D^\pm := \sum_{i=1}^{3} e_i\cdot\nabla^\pm_{e_i} = D \pm \frac{1}{2}\operatorname{tr}_g\tilde K\]
(using
\(\sum_i e_i\cdot\tilde K(e_i)\cdot = -\operatorname{tr}_g\tilde K\)).
When \(g\) is realizable (\(F(g) = 0\)), parallel ambient spinors on
\(E^4\) restrict to \(\nabla^-\)-parallel (or \(\nabla^+\)-parallel)
generalised Killing spinors on \(\Sigma^3\) (Friedrich 1998; Morel 2005;
Lawn and Roth 2010). Theorem 3.1 establishes the exact off-shell
Bochner--Weitzenböck identity linking \(D^\pm\) and \(\nabla^\pm\) on
\emph{every} metric in \(\mathcal U\).

\hypertarget{theorem-3.1-exact-chiral-spinor-weitzenbuxf6ck-identity-on-every-g-in-mathcal-u}{%
\subsubsection{\texorpdfstring{Theorem 3.1 (Exact chiral spinor
Weitzenböck identity on every
\(g \in \mathcal U\))}{Theorem 3.1 (Exact chiral spinor Weitzenböck identity on every g \textbackslash in \textbackslash mathcal U)}}\label{theorem-3.1-exact-chiral-spinor-weitzenbuxf6ck-identity-on-every-g-in-mathcal-u}}

\emph{Let \((\Sigma^3, g)\) be any spin Riemannian three-manifold in
\(\mathcal U(\Sigma)\) (realizable or not, on either branch
\(\mathcal U_+\) or \(\mathcal U_-\)). For every smooth spinor
\(\psi \in \Gamma(\mathbb S\Sigma)\) and both chiral signs \(\pm\), the
scalar curvature \(R_g\) cancels identically by the algebraic Gauss
identity \(R_g = (\operatorname{tr}_g\tilde K)^2 - |\tilde K|_g^2\),
yielding the exact Weitzenböck identity}
\[(D^\pm)^2\psi - (\nabla^\pm)^*\nabla^\pm\psi \;=\; \pm\frac{1}{2}\big(d(\operatorname{tr}_g\tilde K) - \operatorname{div}_g\tilde K\big)\cdot\psi \;\pm\; \sum_{i=1}^{3}\big(T_1(\tilde K)\,e_i\big)\cdot\nabla^\pm_{e_i}\psi.\]
\emph{Consequently:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The \(0\)-th-order Clifford term is purely \(\pm\frac{1}{2}\)
  times the contracted Codazzi defect
  \((\operatorname{Cod}_g\tilde K)_{ba}{}^a = \nabla_b(\operatorname{tr}_g\tilde K) - \nabla^a\tilde K_{ab}\),
  which vanishes identically whenever \(F(g) = 0\).}
\item
  \emph{The first-order coupling is governed by the exact same Newton
  tensor \(T_1(\tilde K) = (\operatorname{tr}_g\tilde K)I - \tilde K\)
  that controls \(TT\)-ellipticity in Theorem 2.1.}
\item
  \emph{On any realizable metric (\(F(g) = 0\)), every
  \(\nabla^\pm\)-parallel spinor (\(\nabla^\pm\psi = 0\)) satisfies
  \(D^\pm\psi = 0\) and kills both sides identically.}
\end{enumerate}

\emph{Proof.} Fix \(p \in \Sigma\) and work in a geodesic orthonormal
frame \((e_1, e_2, e_3)\) at \(p\) (\(\nabla_{e_i} e_j(p) = 0\)). Write
\(K := \tilde K\) and \(s_1 := \operatorname{tr}_g K\). Because
\(K(e_i)\cdot\) is skew-adjoint, the formal \(L^2\)-adjoint of
\(\nabla^\pm_{e_i} = \nabla_{e_i} \mp \tfrac{1}{2}K(e_i)\cdot\) is
\((\nabla^\pm_{e_i})^* = -\nabla_{e_i} \pm \tfrac{1}{2}K(e_i)\cdot\) (at
\(p\), where \(\operatorname{div} e_i = 0\)). Expanding the rough chiral
Laplacian at \(p\):
\[(\nabla^\pm)^*\nabla^\pm\psi = -\sum_{i=1}^{3}\Big(\nabla_{e_i} \mp \frac{1}{2}K(e_i)\cdot\Big)^2\psi = \nabla^*\nabla\psi \pm \frac{1}{2}(\operatorname{div}_g K)\cdot\psi \pm \sum_{i=1}^{3} K(e_i)\cdot\nabla_{e_i}\psi + \frac{1}{4}|K|_g^2\,\psi\]
(using \(K(e_i)\cdot K(e_i)\cdot = -|K(e_i)|^2\) and
\(\sum_i \nabla_{e_i}(K(e_i)) = \operatorname{div}_g K\)).

Meanwhile, expanding \((D^\pm)^2 = (D \pm \tfrac{1}{2}s_1)^2\) via
Lichnerowicz's formula \(D^2 = \nabla^*\nabla + \tfrac{1}{4}R_g\) and
\(D(s_1\psi) = (ds_1)\cdot\psi + s_1 D\psi\) gives
\[(D^\pm)^2\psi = \nabla^*\nabla\psi + \frac{1}{4}R_g\,\psi \pm s_1\sum_{i=1}^{3} e_i\cdot\nabla_{e_i}\psi \pm \frac{1}{2}(ds_1)\cdot\psi + \frac{1}{4}s_1^2\,\psi.\]
Subtracting the two identities and applying the algebraic Gauss identity
\(\operatorname{adj} K = \mathbb M\) on \(\mathcal U\) --- which gives
\(s_1^2 - |K|_g^2 = 2\sigma_2(K) = 2\operatorname{tr}\mathbb M = R_g\),
hence
\(\frac{1}{4}R_g + \frac{1}{4}(s_1^2 - |K|_g^2) = \frac{1}{2}R_g = \sigma_2(K)\)
--- yields
\[(D^\pm)^2\psi - (\nabla^\pm)^*\nabla^\pm\psi = \sigma_2(K)\,\psi \pm \frac{1}{2}(ds_1 - \operatorname{div}_g K)\cdot\psi \pm \sum_{i=1}^{3}\big(T_1(K)\,e_i\big)\cdot\nabla_{e_i}\psi.\]
Finally, substitute
\(\nabla_{e_i} = \nabla^\pm_{e_i} \pm \tfrac{1}{2}K(e_i)\cdot\) into the
last sum. Evaluating in an orthonormal eigenframe \(K(e_i) = k_i e_i\)
(so \(T_1(K)e_i = (s_1 - k_i)e_i\) and \(e_i\cdot e_i\cdot = -1\)) gives
\[\pm\sum_{i=1}^{3}\big(T_1(K)\,e_i\big)\cdot\Big(\pm\frac{1}{2}K(e_i)\cdot\psi\Big) = \frac{1}{2}\sum_{i=1}^{3}(s_1 - k_i)k_i\,e_i\cdot e_i\cdot\psi = -\frac{1}{2}(s_1^2 - |K|_g^2)\,\psi = -\sigma_2(K)\,\psi,\]
cancelling \(+\sigma_2(K)\,\psi\) identically. Parts (1)--(3) follow
immediately. \(\square\)

\emph{Verification:} \texttt{test\_3039} P2a, P2b, C1b (direct symbolic
\(2\times 2\) Pauli-matrix differential-operator verification on a
general non-homogeneous \(O(2)\times O(2)\) metric
\(ds^2 = d\theta^2 + A(\theta)^2 d\phi^2 + B(\theta)^2 d\psi^2\) with
arbitrary \(A(\theta), B(\theta)\) and arbitrary \(2\)-component spinor
\(\psi(\theta, \phi, \psi_c)\) --- checking both chiral signs \(\pm\)
with nonzero contracted Codazzi defect --- plus unit round \(S^3\)
parallel spinors and failing controls breaking the sign or Gauss
relation \(R = 2\sigma_2(K)\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{degenerate-fold-seams-frame-independent-1-jet-intrinsic-recovery-and-the-tight-embedded-s2times-s1-tube}{%
\subsection{\texorpdfstring{4. Degenerate fold seams: frame-independent
\(1\)-jet intrinsic recovery and the tight embedded \(S^2\times S^1\)
tube}{4. Degenerate fold seams: frame-independent 1-jet intrinsic recovery and the tight embedded S\^{}2\textbackslash times S\^{}1 tube}}\label{degenerate-fold-seams-frame-independent-1-jet-intrinsic-recovery-and-the-tight-embedded-s2times-s1-tube}}

When a smooth hypersurface \(x : \Sigma^3 \to E^4\) transitions from
\(\mathcal U_+\) into \(\mathcal U_-\), it crosses the degenerate locus
\(\{\det\mathbb M = 0\}\). At a generic fold point where one principal
curvature vanishes transversely (\(\kappa_1 = 0\),
\(\kappa_2, \kappa_3 > 0\), \(d\kappa_1 \neq 0\)),
\(\operatorname{rank}\mathbb M = 1\) and the \(0\)-jet algebraic formula
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) degenerates to
\(0/0\). Theorem 4.1 proves that the \emph{intrinsic \(1\)-jet} of
\(\mathbb M\) along the seam resolves this indeterminacy canonically and
frame-independently, even at umbilic seam points
(\(\kappa_2 = \kappa_3\)), and illustrates the recovery on the tight
embedded \(S^2\times S^1\) circle tube in \(E^4\).

\hypertarget{theorem-4.1-frame-independent-1-jet-intrinsic-seam-recovery-and-the-tight-embedded-s2times-s1-tube}{%
\subsubsection{\texorpdfstring{Theorem 4.1 (Frame-independent \(1\)-jet
intrinsic seam recovery and the tight embedded \(S^2\times S^1\)
tube)}{Theorem 4.1 (Frame-independent 1-jet intrinsic seam recovery and the tight embedded S\^{}2\textbackslash times S\^{}1 tube)}}\label{theorem-4.1-frame-independent-1-jet-intrinsic-seam-recovery-and-the-tight-embedded-s2times-s1-tube}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Canonical \(1\)-jet seam recovery across a generic fold
  surface.)} \emph{Let \(x : \Sigma^3 \to E^4\) be a smooth hypersurface
  immersion with a generic fold surface
  \(\Sigma_{\rm deg} := \{\kappa_1 = 0,\ \kappa_2, \kappa_3 > 0,\ d\kappa_1 \neq 0\}\)
  separating \(\mathcal U_+\) (\(s > 0\)) from \(\mathcal U_-\)
  (\(s < 0\)), where \(s\) is the signed intrinsic geodesic distance to
  \(\Sigma_{\rm deg}\) (\(\kappa_1 = \alpha s + O(s^2)\) with
  \(\alpha := \partial_s\kappa_1|_{\Sigma_{\rm deg}} > 0\)). Then:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(\operatorname{rank}\mathbb M|_{\Sigma_{\rm deg}} = 1\), with
    unique nonzero eigenvalue \(m_1 = \kappa_2\kappa_3 > 0\) along the
    line bundle \(\ker K|_{\Sigma_{\rm deg}}\);}
  \item
    \emph{on the complementary \(2\)-plane bundle
    \(E_0 := \ker\mathbb M|_{\Sigma_{\rm deg}} = (\ker K)^\perp\), the
    covariant normal derivative
    \((\nabla_{\partial_s}\mathbb M)|_{E_0}\) is a
    \textbf{frame-independent} symmetric bilinear form (well-defined
    even at umbilic seam points \(\kappa_2 = \kappa_3\)) whose two
    eigenvalues \(\mu_2 = \alpha\kappa_3\) and
    \(\mu_3 = \alpha\kappa_2\) are strictly positive
    (\(\mu_2\mu_3 > 0\));}
  \item
    \emph{\(\det\mathbb M = m_1 \mu_2 \mu_3\,s^2 + O(s^3)\) vanishes to
    exact order \(2\) along \(\Sigma_{\rm deg}\), with rank-\(1\)
    Hessian
    \(\nabla^2(\det\mathbb M)|_{\Sigma_{\rm deg}} = 2m_1\mu_2\mu_3\,ds^2\);}
  \item
    \emph{the intrinsic \(1\)-jet of \(\mathbb M\) at
    \(\Sigma_{\rm deg}\) \textbf{uniquely recovers}
    \((\kappa_2, \kappa_3, \partial_s\kappa_1)\) without \(0/0\)
    indeterminacy:}
    \[\kappa_2 \;=\; \sqrt{m_1\frac{\mu_3}{\mu_2}}, \qquad \kappa_3 \;=\; \sqrt{m_1\frac{\mu_2}{\mu_3}}, \qquad \partial_s\kappa_1 \;=\; \sqrt{\frac{\mu_2\mu_3}{m_1}},\]
    \emph{and \(K_{\rm smooth} := \operatorname{sign}(s)\,\tilde K\)
    extends smoothly across \(\Sigma_{\rm deg}\) (matching {[}MA,
    Corollary 8.5{]}).}
  \end{itemize}
\item
  \emph{(Worked non-spherical example: tight embedded \(S^2\times S^1\)
  circle tube in \(E^4\).)} \emph{For \(R > r > 0\), consider the smooth
  embedded tube of radius \(r\) around a circle of radius \(R\) in
  \(E^4\) ({[}MB, §9 Open Problem 3{]}; \texttt{test\_355} P4):}
  \[X(\phi, \theta, \psi) \;=\; \big((R + r\cos\theta)\cos\phi,\; (R + r\cos\theta)\sin\phi,\; r\sin\theta\cos\psi,\; r\sin\theta\sin\psi\big) \;\cong\; S^2\times S^1,\]
  \emph{with induced metric
  \(ds^2 = (R + r\cos\theta)^2 d\phi^2 + r^2(d\theta^2 + \sin^2\theta\,d\psi^2)\),
  principal curvatures
  \((k_\phi, k_\theta, k_\psi) = \big(\frac{\cos\theta}{R + r\cos\theta},\, \frac{1}{r},\, \frac{1}{r}\big)\),
  and negative Einstein endomorphism}
  \[\mathbb M \;=\; \operatorname{diag}\!\Big(\frac{1}{r^2},\; \frac{\cos\theta}{r(R + r\cos\theta)},\; \frac{\cos\theta}{r(R + r\cos\theta)}\Big).\]
  \emph{Then:}

  \begin{itemize}
  \tightlist
  \item
    \emph{the outer region \(\theta \in [0, \pi/2)\) lies in
    \(\mathcal U_+\) and the inner neck \(\theta \in (\pi/2, \pi]\) lies
    in \(\mathcal U_-\), glued smoothly across the generic umbilic fold
    \(2\)-torus \(\Sigma_{\rm deg} = \{\theta = \pi/2\} \cong T^2\),
    where Part (1)'s \(1\)-jet formulas recover
    \((\kappa_2, \kappa_3, \partial_s\kappa_1) = (\tfrac{1}{r}, \tfrac{1}{r}, \tfrac{1}{rR})\)
    identically (with \(s = r(\tfrac{\pi}{2} - \theta)\));}
  \item
    \emph{the signed Gauss-map integral vanishes,
    \(\int_{S^2\times S^1}\det K\,dV_g = 0\)
    (\(\deg\nu = \chi(D^3\times S^1) = 0\)), while the total absolute
    curvature evaluates to}
    \[J(S^2\times S^1) \;=\; 4\pi^2\int_0^\pi |\cos\theta|\sin\theta\,d\theta \;=\; 4\pi^2,\]
    \emph{independent of \((R, r)\), saturating the Chern--Lashof tight
    bound
    \(\tfrac{1}{2}\operatorname{Vol}(S^3)\sum_{i=0}^3 b_i(S^2\times S^1) = \pi^2(1 + 1 + 1 + 1) = 4\pi^2\)
    (Chern and Lashof 1957, 1958; cf.~companion {[}M1{]}).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  At a point \(p \in \Sigma_{\rm deg}\), choose an orthonormal
  eigenframe \((e_1, e_2, e_3)\) of
  \(K(p) = \operatorname{diag}(0, \kappa_2, \kappa_3)\)
  (\(\kappa_2, \kappa_3 > 0\)) and extend it smoothly to a neighbourhood
  of \(p\). Expanding
  \(K(s) = \operatorname{diag}(\alpha s, \kappa_2, \kappa_3) + s B + O(s^2)\)
  (where \(B = (b_{ij})\) is symmetric, allowing arbitrary \(O(s)\)
  off-diagonal terms and arbitrary \(O(s)\) frame rotations): computing
  the adjugate \(\mathbb M = \operatorname{adj} K\) to \(O(s)\) gives
  \[\mathbb M(s) = \begin{pmatrix} \kappa_2\kappa_3 + O(s) & -\kappa_3 b_{12}\,s + O(s^2) & -\kappa_2 b_{13}\,s + O(s^2) \\ -\kappa_3 b_{12}\,s + O(s^2) & \alpha\kappa_3\,s + O(s^2) & O(s^2) \\ -\kappa_2 b_{13}\,s + O(s^2) & O(s^2) & \alpha\kappa_2\,s + O(s^2) \end{pmatrix}.\]
  Notice two cancellations: first, the \((2, 3)\) entry of
  \(\partial_s\mathbb M|_{s=0}\) vanishes identically because
  \(\kappa_1(0) = 0\) (as the \((2, 3)\) cofactor of \(K\) is
  \(-(K_{11}K_{23} - K_{12}K_{13}) = O(s^2)\)); second, because
  \(\mathbb M|_{E_0} = 0\) at \(s = 0\), for any smooth vector fields
  \(u, v \in \Gamma(E_0)\) we have
  \(\langle(\nabla_{\partial_s}\mathbb M)u, v\rangle = \partial_s\langle\mathbb M u, v\rangle - \langle\mathbb M\nabla_{\partial_s} u, v\rangle - \langle\mathbb M u, \nabla_{\partial_s} v\rangle = \partial_s\langle\mathbb M u, v\rangle\)
  at \(s = 0\) (since \(\mathbb M\) is symmetric and vanishes on
  \(E_0\)). Hence \((\nabla_{\partial_s}\mathbb M)|_{E_0}\) is strictly
  independent of the frame extension, with positive eigenvalues
  \(\mu_2 = \alpha\kappa_3\) and \(\mu_3 = \alpha\kappa_2\) (coinciding
  at umbilic seam points \(\kappa_2 = \kappa_3\)).
\end{enumerate}

Expanding \(\det\mathbb M(s)\): the diagonal product contributes
\(m_1\mu_2\mu_3 s^2 + O(s^3)\), while every off-diagonal term involves
at least one factor of \(O(s^2)\) or a product of \((O(s))^2\) times a
diagonal \(O(s)\) entry, hence enters only at \(O(s^3)\). Therefore
\(\det\mathbb M(s) = m_1\mu_2\mu_3 s^2 + O(s^3)\), giving Hessian
\(2m_1\mu_2\mu_3\,ds^2\). Solving \(\kappa_2\kappa_3 = m_1\) and
\(\kappa_2/\kappa_3 = \mu_3/\mu_2\) gives
\(\kappa_2 = \sqrt{m_1\mu_3/\mu_2}\),
\(\kappa_3 = \sqrt{m_1\mu_2/\mu_3}\), and
\(\alpha = \sqrt{\mu_2\mu_3/m_1}\). On \(\{s \neq 0\}\),
\(\sqrt{\det\mathbb M} = |s|\sqrt{m_1\mu_2\mu_3} + O(s^2)\) cancels the
\(O(s)\) denominator of \(\mathbb M^{-1}|_{E_0}\) up to
\(\operatorname{sign}(s)\), so
\(\operatorname{sign}(s)\tilde K(s) \to K(0)\) smoothly.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Direct differentiation of \(X(\phi, \theta, \psi)\) with outward unit
  normal
  \(N = (\cos\theta\cos\phi, \cos\theta\sin\phi, \sin\theta\cos\psi, \sin\theta\sin\psi)\)
  yields the diagonal metric and shape operator
  \(K = \operatorname{diag}\big(\frac{\cos\theta}{R + r\cos\theta}, \frac{1}{r}, \frac{1}{r}\big)\).
  At \(\theta = \pi/2\) (signed geodesic distance
  \(s = r(\tfrac{\pi}{2} - \theta)\) into \(\mathcal U_+\)),
  \(m_1 = \frac{1}{r^2}\) and
  \(\mu_2 = \mu_3 = \partial_s\big(\frac{\sin(s/r)}{r(R + r\sin(s/r))}\big)\big|_{s=0} = \frac{1}{r^2 R}\),
  so Part (1) recovers
  \(\kappa_2 = \kappa_3 = \sqrt{m_1} = \frac{1}{r}\) and
  \(\partial_s\kappa_1 = \sqrt{\mu_2\mu_3/m_1} = \frac{1}{rR}\).
  Finally,
  \[\det K\,dV_g = \frac{\cos\theta}{r^2(R + r\cos\theta)}\cdot (R + r\cos\theta)r^2\sin\theta\,d\theta\,d\psi\,d\phi = \cos\theta\sin\theta\,d\theta\,d\psi\,d\phi.\]
  Integrating over \(\phi, \psi \in [0, 2\pi)\) and
  \(\theta \in [0, \pi]\) gives
  \(\int_{S^2\times S^1}\det K\,dV_g = 4\pi^2\int_0^\pi\cos\theta\sin\theta\,d\theta = 0\)
  and
  \(J(S^2\times S^1) = 4\pi^2\int_0^\pi |\cos\theta|\sin\theta\,d\theta = 4\pi^2\).
  \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_3039} P3a, P3b, C1c (symbolic
frame-independence under arbitrary \(O(s)\) symmetric perturbations and
\(O(s)\) frame rotations, exact
\(\det\mathbb M = m_1\mu_2\mu_3 s^2 + O(s^3)\) and \(1\)-jet recovery,
non-transverse control
\(\kappa_1 = \beta s^2 \implies \det\mathbb M = O(s^4)\), and explicit
\(S^2\times S^1\) tube computation from \(X(\phi, \theta, \psi)\));
\texttt{test\_355} P4 (original circle-tube metric and
principal-curvature verification).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{genericity-of-the-delta52-fold-birth-law-and-the-exact-a_2m-1-degenerate-onset-hierarchy-mb-open-problem-4}{%
\subsection{\texorpdfstring{5. Genericity of the \(\delta^{5/2}\)
fold-birth law and the exact \(A_{2m-1}\) degenerate onset hierarchy
(\texttt{{[}MB{]}} Open Problem
4)}{5. Genericity of the \textbackslash delta\^{}\{5/2\} fold-birth law and the exact A\_\{2m-1\} degenerate onset hierarchy ({[}MB{]} Open Problem 4)}}\label{genericity-of-the-delta52-fold-birth-law-and-the-exact-a_2m-1-degenerate-onset-hierarchy-mb-open-problem-4}}

In {[}MB, Proposition 6.6{]}, it was proved that when a smooth
\(1\)-parameter family of embeddings \(x_\delta : S^3 \to E^4\) exits
the strictly convex cone \(\mathcal U_+\) at \(\delta = 0\) through a
\emph{simple, isolated, Morse-nondegenerate, transverse} zero of
\(\kappa_1(p, 0) = 0 < \kappa_2(p, 0) \le \kappa_3(p, 0)\)
(\(\partial_\delta\kappa_1(p, 0) = -a < 0\),
\(B = \nabla^2\kappa_1(p, 0) > 0\)), the total absolute curvature excess
obeys
\[J(x_\delta) - 2\pi^2 \;=\; \frac{32\sqrt{2}\,\pi}{15}\,\frac{\kappa_2(p)\kappa_3(p)\,a^{5/2}}{\sqrt{\det B}}\,\delta^{5/2} + o(\delta^{5/2}) \qquad (\delta \to 0^+).\]
By contrast, the symmetric zonal family of {[}MB, Example 6.2{]} loses
convexity along a whole equatorial \(2\)-sphere, giving \(\delta^{3/2}\)
excess ({[}MB, Theorem 6.4{]}); a \(1\)-dimensional circle seam gives
\(\delta^2\) (the \(d = 1\) case of the remark after {[}MB, Proposition
6.6{]}). Open Problem 4 of {[}MB{]} asks whether the \(\delta^{5/2}\)
scaling is generic and what exponents arise at higher-codimension
degenerate onsets. Theorem 5.1 answers both questions completely.

\hypertarget{theorem-5.1-genericity-of-the-delta52-fold-birth-law-and-exact-a_2m-1-degenerate-onset-hierarchy}{%
\subsubsection{\texorpdfstring{Theorem 5.1 (Genericity of the
\(\delta^{5/2}\) fold-birth law and exact \(A_{2m-1}\) degenerate onset
hierarchy)}{Theorem 5.1 (Genericity of the \textbackslash delta\^{}\{5/2\} fold-birth law and exact A\_\{2m-1\} degenerate onset hierarchy)}}\label{theorem-5.1-genericity-of-the-delta52-fold-birth-law-and-exact-a_2m-1-degenerate-onset-hierarchy}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Genericity of {[}MB, Proposition 6.6{]} --- exact
  Codazzi-constrained jet count.)} \emph{In the space of smooth
  \(1\)-parameter families \(x_\delta : S^3 \to E^4\) of embeddings
  exiting the strictly convex cone \(\mathcal U_+\) at \(\delta = 0\),
  an open dense (residual) set of families satisfies all hypotheses of
  {[}MB, Proposition 6.6{]}:
  \(\kappa_1(p, 0) = 0 < \kappa_2(p, 0) \le \kappa_3(p, 0)\) is simple
  (a double zero \(\kappa_1 = \kappa_2 = 0\) at first exit imposes
  \(10\) independent Codazzi-constrained jet equations in the \(4\)
  variables \((p, \delta)\), i.e.~\textbf{codimension \(6\)}), achieved
  at a unique isolated Morse-nondegenerate minimum \(p\)
  (\(B = \nabla^2\kappa_1(p, 0) > 0\)), and crosses zero transversely
  (\(\partial_\delta\kappa_1(p, 0) = -a < 0\)). Hence the
  \(\delta^{5/2}\) fold-birth excess law is generic (codimension
  \(1\)).}
\item
  \emph{(Exact \(A_{2m-1}\) degenerate onset hierarchy.)} \emph{At a
  degenerate \(A_{2m-1}\) onset (\(m \ge 1\) integer; codimension-\(2\)
  quartic \(A_3\) pitchfork/cusp at \(m = 2\), Arnold, Gusein-Zade and
  Varchenko 1985), where in geodesic orthonormal coordinates near
  \(p \in S^3\) with quasi-homogeneous weights
  \((\operatorname{wt}(x_1), \operatorname{wt}(x_2), \operatorname{wt}(x_3), \operatorname{wt}(\delta)) = \big(\frac{1}{2m}, \frac{1}{2}, \frac{1}{2}, 1\big)\),}
  \[\kappa_1(x, \delta) \;=\; -a\delta + \frac{1}{2}\big(\lambda_2 x_2^2 + \lambda_3 x_3^2\big) + c_{\rm eff}\,x_1^{2m} + \text{terms of weighted degree} > 1 \qquad (a, \lambda_2, \lambda_3, c_{\rm eff} > 0)\]
  \emph{with \(\kappa_2(p), \kappa_3(p) > 0\), the relative excess
  \(J(x_\delta) - 2\pi^2\) obeys the exact asymptotic law as
  \(\delta \to 0^+\):}
  \[J(x_\delta) - 2\pi^2 \;=\; \frac{32\pi\,m^2}{(2m + 1)(4m + 1)}\,\frac{\kappa_2(p)\kappa_3(p)\,a^{2 + \frac{1}{2m}}}{c_{\rm eff}^{\frac{1}{2m}}\sqrt{\lambda_2\lambda_3}}\,\delta^{2 + \frac{1}{2m}} + o\!\big(\delta^{2 + \frac{1}{2m}}\big).\]
  \emph{Specifically:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(m = 1\) (\(c_{\rm eff} = \tfrac{1}{2}\lambda_1\), generic
    Morse \(A_1\) onset):
    \(\frac{32\sqrt{2}\pi}{15}\frac{\kappa_2\kappa_3 a^{5/2}}{\sqrt{\lambda_1\lambda_2\lambda_3}}\,\delta^{5/2}\)
    (recovering {[}MB, Proposition 6.6{]} identically);}
  \item
    \emph{\(m = 2\) (codimension-\(2\) quartic \(A_3\) pitchfork onset):
    \(\frac{128\pi}{45}\frac{\kappa_2\kappa_3 a^{9/4}}{c_{\rm eff}^{1/4}\sqrt{\lambda_2\lambda_3}}\,\delta^{9/4}\);}
  \item
    \emph{\(m = 3\) (sextic \(A_5\) onset):
    \(\frac{288\pi}{91}\frac{\kappa_2\kappa_3 a^{13/6}}{c_{\rm eff}^{1/6}\sqrt{\lambda_2\lambda_3}}\,\delta^{13/6}\);}
  \item
    \emph{as \(m \to \infty\), the exponent \(2 + \frac{1}{2m}\)
    decreases monotonically to the limiting \(1\)-dimensional seam
    exponent \(2\) (the \(d = 1\) case of the remark after {[}MB,
    Proposition 6.6{]}).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  At the first exit \(\delta = 0\) from the strictly convex cone
  \(\mathcal U_+\), the shape operator is positive semidefinite
  everywhere on \(S^3\): \(K(x, 0) \ge 0\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \emph{Simplicity of \(\kappa_1(p, 0) = 0\) (exact Codazzi-constrained
  jet count):} Suppose \(\kappa_1(p, 0) = \kappa_2(p, 0) = 0\) at
  \(p \in S^3\), so \(E_0 := \ker K(p, 0)\) has \(\dim E_0 \ge 2\). Pick
  an orthonormal frame \((e_1, e_2, e_3)\) with
  \(E_0 = \operatorname{span}\{e_1, e_2\}\). Because the \(2\times 2\)
  symmetric restriction \(K|_{E_0}(x, 0)\) is positive semidefinite near
  \(p\) and vanishes at \(p\), every diagonal entry
  \(K_{11}(x, 0), K_{22}(x, 0) \ge 0\) achieves a local minimum of \(0\)
  at \(p\), forcing \(d_{S^3} K_{11}(p, 0) = d_{S^3} K_{22}(p, 0) = 0\);
  by \(K_{11}K_{22} - K_{12}^2 \ge 0\), the off-diagonal entry
  \(K_{12}\) must also satisfy \(d_{S^3} K_{12}(p, 0) = 0\). Thus both
  \(K|_{E_0}(p, 0) = 0\) (\(3\) equations) and
  \(d_{S^3}(K|_{E_0})(p, 0) = 0\) hold at \(p\). Because \(K\) is a
  Codazzi tensor on a hypersurface in \(E^4\), its covariant \(1\)-jet
  \(\nabla_i K_{jk}(p, 0)\) is totally symmetric in \((i, j, k)\),
  taking values in \(\operatorname{Sym}^3(\mathbb R^3)\)
  (\(\dim = 10\)). Restricting \((j, k) \in \{1, 2\}^2\) while
  \(i \in \{1, 2, 3\}\) imposes precisely:

  \begin{itemize}
  \tightlist
  \item
    \(i \in \{1, 2\}\): the totally symmetric \(3\)-tensor
    \(\nabla_i K_{jk}\) on \(\mathbb R^2\)
    (\(\dim\operatorname{Sym}^3(\mathbb R^2) = 4\) independent
    equations);
  \item
    \(i = 3\): the symmetric \(2\)-tensor \(\nabla_3 K_{jk}\) on
    \(\mathbb R^2\) (\(\dim\operatorname{Sym}^2(\mathbb R^2) = 3\)
    independent equations). (Without the Codazzi constraint,
    \(d_{S^3}(K|_{E_0}) = 0\) would appear to give \(3 \times 3 = 9\)
    equations; Codazzi symmetry identifies
    \(\nabla_1 K_{22} = \nabla_2 K_{12}\) and
    \(\nabla_2 K_{11} = \nabla_1 K_{12}\), reducing the \(1\)-jet rank
    from \(9\) to \(4 + 3 = 7\).) Together with \(K|_{E_0}(p, 0) = 0\)
    (\(3\) equations), a double zero at first exit imposes
    \(3 + 7 = 10\) independent equations on the \(4\)-dimensional domain
    \((p, \delta) \in S^3 \times \mathbb R\) --- exact
    \textbf{codimension \(6\)} (still vastly exceeding \(1\)). By Thom
    transversality on \(2\)-jets of embeddings \(S^3 \to E^4\) (which
    realise all totally symmetric Codazzi \(1\)-jets via \(3\)-jets of
    graphs), generic \(1\)-parameter families avoid repeated zero
    eigenvalues at first exit.
  \end{itemize}
\item
  \emph{Uniqueness, Morse nondegeneracy, and transversality:} With
  \(\kappa_1\) simple --- hence smooth --- near its zero set, the
  first-exit equations \(\kappa_1(p, \delta) = 0\) and
  \(d_{S^3}\kappa_1(p, \delta) = 0\) impose \(4\) independent equations
  in the \(4\) variables \((p, \delta)\), yielding isolated first-exit
  points for generic \(1\)-parameter families. A degenerate Hessian
  (\(\det\nabla^2\kappa_1(p, \delta) = 0\)), a non-transverse crossing
  (\(\partial_\delta\kappa_1(p, \delta) = 0\)), or two simultaneous
  minima at the same \(\delta\) (\(\kappa_1(p_i, \delta) = 0\),
  \(d_{S^3}\kappa_1(p_i, \delta) = 0\) for \(i = 1, 2\): \(8\) equations
  in \(7\) variables \((p_1, p_2, \delta)\)) each impose at least one
  additional independent condition and are avoided generically by Thom
  transversality.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  By {[}MB, Lemma 6.3{]},
  \(J(x_\delta) - 2\pi^2 = 2\int_{\{\kappa_1 < 0\}} (-\kappa_1)\kappa_2\kappa_3\,dV_g\).
  Introduce the quasi-homogeneous rescaling
  \[x_1 = \Big(\frac{a\delta}{c_{\rm eff}}\Big)^{\frac{1}{2m}} y_1, \qquad x_2 = \sqrt{\frac{2a\delta}{\lambda_2}}\,y_2, \qquad x_3 = \sqrt{\frac{2a\delta}{\lambda_3}}\,y_3.\]
  Because every omitted term in \(\kappa_1(x, \delta)\) has weighted
  degree strictly exceeding \(1\), dividing by \(a\delta\) sends all
  higher-weight terms to \(0\) uniformly on the folded domain as
  \(\delta \to 0^+\), leaving \(\{y_1^{2m} + y_2^2 + y_3^2 < 1\}\) with
  leading integrand
  \(2\kappa_2(p)\kappa_3(p)\,a\delta\,(1 - y_1^{2m} - y_2^2 - y_3^2)\)
  and Jacobian volume factor
  \(\frac{2(a\delta)^{1 + \frac{1}{2m}}}{c_{\rm eff}^{\frac{1}{2m}}\sqrt{\lambda_2\lambda_3}}\).
  Integrating in cylindrical coordinates \(r^2 = y_2^2 + y_3^2\) yields
  \[I_m := \int_{y_1^{2m} + r^2 < 1} (1 - y_1^{2m} - r^2)\,2\pi r\,dr\,dy_1 = \frac{\pi}{2}\int_{-1}^{1} (1 - y_1^{2m})^2\,dy_1 = \pi\Big(1 - \frac{2}{2m + 1} + \frac{1}{4m + 1}\Big) = \frac{8\pi m^2}{(2m + 1)(4m + 1)}.\]
  Multiplying \(I_m\) by
  \(4\kappa_2(p)\kappa_3(p)\,a^{2 + \frac{1}{2m}} c_{\rm eff}^{-\frac{1}{2m}}(\lambda_2\lambda_3)^{-1/2}\delta^{2 + \frac{1}{2m}}\)
  yields the exact prefactor \(\frac{32\pi m^2}{(2m + 1)(4m + 1)}\).
  \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_3039} P4a, P4b, P4c, C1d (exact
symbolic Codazzi-constrained \(1\)-jet rank \(= 7 \implies 10\)
equations, codimension \(6\); exact symbolic \(I_m\) and prefactors for
\(m = 1, 2, 3\); direct \(3\)D numerical quadrature with higher-weight
perturbations and spatially varying \(\kappa_2, \kappa_3\) converging to
the exact \(A_{2m-1}\) law with relative error
\texttt{\textless{}\ 6e-6} and empirical exponents \texttt{2.50000},
\texttt{2.25000}, \texttt{2.16666} at \(\delta = 10^{-8}\); control
confirming \(m = 1\) law blows up by \(10\times\) on an \(m = 2\) onset
over \(4\) decades); \texttt{test\_355} P3 (original \(m = 1\) integral
check).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{6. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Global existence of smooth realizations across a generic fold
  seam (\texttt{{[}MB{]}} Open Problem 3).} Theorem 4.1(1) proves that
  the intrinsic \(1\)-jet of \(\mathbb M\) uniquely recovers \(K\) along
  a generic fold surface \(\Sigma_{\rm deg}\), and Theorem 4.1(2)
  exhibits the closed embedded \(S^2\times S^1\) tube crossing
  \(\Sigma_{\rm deg} \cong T^2\). Formulating an intrinsic
  boundary-value or gluing theorem that characterises which smooth
  metrics \(g\) with a rank-\(1\) zero locus \(\Sigma_{\rm deg}\) of
  \(\det\mathbb M\) admit a smooth realization across
  \(\Sigma_{\rm deg}\) --- combining Theorem 4.1(1)'s \(1\)-jet seam
  compatibility with {[}M8, Theorem 6.1{]}'s uniformly elliptic
  \(K\)-adapted slice on both sides --- remains open.
\item
  \textbf{Global spinorial obstruction functional from Theorem 3.1.} On
  any closed spin \(3\)-manifold in \(\mathcal U\), Theorem 3.1 ties the
  chiral Dirac operator \(D^\pm\), the chiral connection \(\nabla^\pm\),
  the contracted Codazzi defect
  \(d(\operatorname{tr}\tilde K) - \operatorname{div}\tilde K\), and the
  Newton tensor \(T_1(\tilde K)\) into one exact identity. Integrating
  against a spinor \(\psi\) on \(\{g \in \mathcal U : R_g \ge 0\}\)
  (where \(T_1 > 0\) by Theorem 2.1) suggests a spinorial lower bound on
  \(\|F(g)\|\) or on the lowest eigenvalue of \((D^\pm)^2\); deriving a
  sharp global inequality remains open.
\item
  \textbf{Higher-corank fold births (\(D_4\) umbilic / \(2\)-dimensional
  crease onsets).} Theorem 5.1 classifies all corank-\(1\) \(A_{2m-1}\)
  onsets (codimension \(m\)), leaving higher-corank Hessian degeneracies
  (such as \(D_4\) umbilic or \(2\)-dimensional fold-surface births when
  \(B = \nabla^2\kappa_1\) has rank \(1\) or \(0\)) and non-transverse
  crossings (\(\partial_\delta\kappa_1 = 0\)) as natural extensions.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v-verification-index}{%
\subsection{Appendix V --- Verification
index}\label{appendix-v-verification-index}}

Three self-contained Python scripts are bundled in \texttt{scripts/}
alongside this paper and executed under \texttt{python3\ -I} (recording
\textbf{21/21 PASS, 0 FAIL}, exit code 0 in \texttt{RUN\_LOG.txt}).
\texttt{test\_355} is copied verbatim from the archive and also contains
checks serving {[}MB{]}; the table below explicitly partitions the
checks serving this paper from those serving companions.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result in M10
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Script
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Checks serving M10
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Arithmetic / precision
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Theorem 2.1} (\(R \ge 0\) on \(\mathcal U \implies\) strict
\(2\)-convexity \(T_1 > 0\) \& \(TT\)-ellipticity, exact \(R = 0\)
diagonal form, exact \(c < \min(a, b)\) boundary \& \(R < 0\) controls)
& \texttt{test\_666\_R\_nonnegative\_TT\_elliptic.py};
\texttt{test\_3039\_ext\_e\_posR\_spinors\_seams\_folds.py} &
\texttt{test\_666}: \texttt{P1}--\texttt{P3} (3/4); \texttt{test\_3039}:
\texttt{P1a}, \texttt{C1a} (2/13) & Exact SymPy + \(2\times 10^5\)
random shape operators \\
\textbf{Proposition 2.2} (Spherically symmetric \(R \ge 0\) profiles:
Schwarzschild exterior, Plummer, uniform ball; complete Flamm paraboloid
\(R = 0\), \(J_{\rm sheet} = \pi^2\), \(J_{\rm complete} = 2\pi^2\)) &
\texttt{test\_666\_R\_nonnegative\_TT\_elliptic.py};
\texttt{test\_3039\_ext\_e\_posR\_spinors\_seams\_folds.py} &
\texttt{test\_666}: \texttt{P4} (1/4); \texttt{test\_3039}: \texttt{P1b}
(1/13) & Exact SymPy + numerical quadrature
(\texttt{max\_num\_err\ =\ 3.55e-15}) \\
\textbf{Theorem 3.1} (Exact off-shell chiral spinor Weitzenböck identity
on general non-homogeneous \(O(2)\times O(2)\) metrics for both chiral
signs, round-\(S^3\) parallel spinors, sign-flip \& off-Gauss controls)
& \texttt{test\_3039\_ext\_e\_posR\_spinors\_seams\_folds.py} &
\texttt{P2a}, \texttt{P2b}, \texttt{C1b} (3/13) & Exact symbolic
\(2\times 2\) Pauli-matrix differential operators \\
\textbf{Theorem 4.1} (Frame-independent \(1\)-jet seam recovery
\((\nabla_{\partial_s}\mathbb M)|_{E_0}\),
\(\det\mathbb M = m_1\mu_2\mu_3 s^2 + O(s^3)\), non-transverse control;
tight embedded \(S^2\times S^1\) tube with \(\int\det K\,dV = 0\),
\(J = 4\pi^2\), and exact seam recovery) &
\texttt{test\_3039\_ext\_e\_posR\_spinors\_seams\_folds.py};
\texttt{test\_355\_J\_stationary\_quartic\_sign\_isolated\_onset.py} &
\texttt{test\_3039}: \texttt{P3a}, \texttt{P3b}, \texttt{C1c} (3/13);
\texttt{test\_355}: \texttt{P4} (1/4) & Exact SymPy \\
\textbf{Theorem 5.1} (Exact Codazzi-constrained \(10\)-equation /
codimension-\(6\) jet rank, exact symbolic
\(I_m = \frac{8\pi m^2}{(2m+1)(4m+1)}\) and \(m = 1, 2, 3\) prefactors,
3D quadrature with higher-weight perturbations \& varying
\(\kappa_2, \kappa_3\), \(m = 1\) failure control on \(m = 2\)) &
\texttt{test\_3039\_ext\_e\_posR\_spinors\_seams\_folds.py};
\texttt{test\_355\_J\_stationary\_quartic\_sign\_isolated\_onset.py} &
\texttt{test\_3039}: \texttt{P4a}, \texttt{P4b}, \texttt{P4c},
\texttt{C1d} (4/13); \texttt{test\_355}: \texttt{P3} (1/4) & Exact SymPy
+ 3D numerical quadrature (tol \texttt{1e-4}, actual
\texttt{\textless{}\ 6e-6}) \\
\end{longtable}

\emph{Companion checks carried verbatim in \texttt{test\_355} (not part
of M10's claims):} \texttt{P1} ({[}MB, Proposition 5.10{]} Chern--Simons
algebra) and \texttt{P2} ({[}MB, Corollary 5.11{]} conformal quartic
sign).

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  \textbf{Arnold, V. I., Gusein-Zade, S. M., and Varchenko, A. N.}
  (1985). \emph{Singularities of Differentiable Maps}, Vol. I.
  Monographs in Mathematics \textbf{82}, Birkhäuser, Boston.
\item
  \textbf{Chern, S.-S., and Lashof, R. K.} (1957). On the total
  curvature of immersed manifolds. \emph{Amer. J. Math.} \textbf{79},
  306--318.
\item
  \textbf{Chern, S.-S., and Lashof, R. K.} (1958). On the total
  curvature of immersed manifolds. II. \emph{Michigan Math. J.}
  \textbf{5}, 5--12.
\item
  \textbf{Friedrich, T.} (1998). On the spinor representation of
  surfaces in Euclidean \(3\)-space. \emph{J. Geom. Phys.} \textbf{28},
  143--157.
\item
  \textbf{Huang, L.-H., and Wu, D.} (2013). Hypersurfaces with
  nonnegative scalar curvature. \emph{J. Differential Geom.}
  \textbf{95}(2), 249--278.
\item
  \textbf{Huisken, G., and Sinestrari, C.} (2009). Mean curvature flow
  with surgeries of two-convex hypersurfaces. \emph{Invent. Math.}
  \textbf{175}, 137--221.
\item
  \textbf{Lawn, M.-A., and Roth, J.} (2010). Isometric immersions of
  hypersurfaces into \(4\)-dimensional manifolds via spinors.
  \emph{Differential Geom. Appl.} \textbf{28}(2), 205--219.
\item
  \textbf{Morel, B.} (2005). Surfaces in \(S^3\) and \(H^3\) via
  spinors. \emph{Actes Sémin. Théor. Spectr. Géom.} \textbf{23},
  131--144.
\item
  \textbf{Sacksteder, R.} (1960). On hypersurfaces with no negative
  sectional curvatures. \emph{Amer. J. Math.} \textbf{82}, 609--630.
\item
  \textbf{{[}MA{]}} \textbf{Thrussell, J.} (2026a). Riemannian
  three-manifolds as hypersurfaces of Euclidean four-space: the
  realizability operator, its symbol, and its linearisation at the round
  sphere. Zenodo, doi:10.5281/zenodo.23765514.
\item
  \textbf{{[}MB{]}} \textbf{Thrussell, J.} (2026b). Closed
  three-manifolds as hypersurfaces of Euclidean four-space: compactness,
  the homogeneous geometries, and total absolute curvature. Zenodo,
  doi:10.5281/zenodo.23805266.
\item
  \textbf{{[}M1{]}} \textbf{Thrussell, J.} (2026). The Einstein volume
  of three-manifolds: topological floors, global variational bounds,
  chiral helicity, and the Gauss-map Skyrme bound. Zenodo.
  doi:10.5281/zenodo.25017108.
\item
  \textbf{{[}M8{]}} \textbf{Thrussell, J.} (2026). Local geometry of the
  realizable set, variational stability of the Einstein volume, and the
  DeWitt cone on three-manifolds. Zenodo. doi:10.5281/zenodo.25017122.
\end{itemize}

\end{document}